\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{6A467B}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Vulnerable rook placements},pdfauthor={Jaden Wong},pdfsubject={Single square losses on Ferrers boards with equal rook numbers}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Enumerative combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Vulnerable rook placements\par}
\vspace{.55em}
\noindent{\Large Single square losses on Ferrers boards with equal rook numbers\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Two Ferrers boards with equal rook numbers can respond differently to the loss of one square. We measure the largest fraction of full placements destroyed by a single loss. This fraction is the reciprocal of the smallest number of available choices at a column introducing new rows. Within each full-rank rook equivalence class we give a product formula for the distribution of this fraction and count the optimal boards. A multivariate refinement records how many columns introduce rows at each choice level.
\end{abstract}
\section{Loss of a square}
A Ferrers board has $n$ columns of positive heights $b_1\le\cdots\le b_n$. Column $i$ consists of rows $1$ through $b_i$. A full placement chooses a square in every column with no repeated row. We assume $b_i\ge i$ for each $i$, exactly the condition that a full placement exists. The first $i$ rooks need at least $i$ available rows and the diagonal placement proves sufficiency.

Suppose one square can become unusable after the board is chosen. We measure the largest fraction $L$ of full placements containing any one square. The damaged board need not be Ferrers. This is a question about survival of existing placements, with no attempt to reposition their rooks.

For heights $(1,3)$ both full placements use the bottom square of the first column. For heights $(2,2)$ there are also two full placements but each square occurs in just one. These two boards have identical numbers of placements of every cardinality. The larger example with eight columns studied below has 200 boards in one class, only three of which achieve the best possible loss fraction.

\section{The choice levels}
Put $c_i=b_i-i+1$. The available rows in column $i$, after any legal choices in earlier columns, number exactly $c_i$. All earlier rows are present in this column. Thus the total number of full placements is $\prod_i c_i$ and sequentially choosing a uniform available row gives a uniform full placement.

Let $r_j$ denote the number of placements of $j$ nonattacking rooks with at most one per column. Recall the Ferrers board factorization of Goldman, Joichi and White \cite{gjw},
\[
 \prod_{i=1}^n(x+c_i)=\sum_{j=0}^n r_j(x)_{n-j},
 \qquad (x)_k=x(x-1)\cdots(x-k+1).
\]
Indeed add $x$ new rows common to all columns. Direct counting gives the left side. If exactly $j$ rooks lie in the original board, the others use distinct new rows, giving the right side. This proves equality for all nonnegative integers $x$ and hence as polynomials. Here $(x)_0=1$.

It follows that for fixed $n$ two such boards have all rook numbers equal precisely when their lists of choice levels are permutations of one another. One direction uses unique polynomial factorization, the other the independence of the falling factorials of distinct degrees. A positive integer list represents a board exactly when
\[
 c_{i+1}\ge c_i-1
\]
since this is the height monotonicity condition. We call index $i$ a start if it is first or $b_i>b_{i-1}$. Equivalently a noninitial index fails to be a start precisely when its level is one less than the preceding level.

\section{The largest square probability}
\begin{thm}
Set $K=\min\{c_i:i\text{ is a start}\}$. Then $L=1/K$.
\end{thm}
\begin{proof}
Fix a row and let $i$ be its first column. At that column it is certainly unused and is chosen with probability $1/c_i$. At column $j\ge i$ its probability of being chosen is
\[
 p_j=\frac1{c_j}\prod_{t=i}^{j-1}(1-1/c_t).
\]
At each preceding step survival conditional on being unused has the indicated probability. In particular
\[
 c_{j+1}p_{j+1}=(c_j-1)p_j .
\]
This identity holds even if the row is exhausted with certainty. Since $c_{j+1}\ge c_j-1$, the probabilities are nonincreasing. The largest value in a row is therefore achieved at its introduction. The columns introducing rows are exactly the starts, proving the formula.
\end{proof}
In a constant-height run each old row retains its individual probability from column to column. A late column may have only one available row, yet that row depends on all the earlier choices. The minimum over starts is what accounts for this distinction.

\section{Counting boards at each loss threshold}
Write $v_j$ for the multiplicity of choice level $j$, let $d$ be the highest occupied level and put $v_{d+1}=0$. All positive-level multisets are possible since their increasing order is legal. Set $\binom ba=0$ if $a>b$ for nonnegative integers.
\begin{thm}
The number of boards in the class with $K\ge t$, for integer $t\ge1$, is
\[
 H(t)=\prod_{\substack{1\le j\le d\\j<t}}\binom{v_{j+1}}{v_j}
 \prod_{\substack{1\le j\le d\\j\ge t}}
 \binom{v_j+v_{j+1}}{v_j}.
\]
The optimum loss is $1/k_*$, where
\[
 k_*=\min\{j\ge1:v_j>v_{j+1}\}.
\]
There are exactly $H(k_*)$ optimal boards.
\end{thm}
\begin{proof}
Build the level word from the highest level downwards. When adding all $a=v_j$ copies of the current smallest level to the word on larger letters, the possible places for a run of copies are the beginning and the positions immediately after the $b=v_{j+1}$ occurrences of $j+1$. A larger predecessor would violate the allowed downward step. The letter following a run, if present, is larger than $j$ and imposes no further restriction.

Conversely erasing the smallest letters leaves a legal word. A gap so removed after $j+1$ can only expose a successor at least $j+1$. That successor is a start before and after the removal. At the beginning a newly exposed initial letter was also a start before removal. Thus insertion and removal preserve the status of every higher letter, and the run lengths are unique data.

Unrestricted insertion distributes $a$ identical letters among $b+1$ places in $\binom{a+b}a$ ways. If $j<t$ none can start. The initial place must be empty and each other place can receive at most one copy. This gives $\binom ba$ ways. Multiplication proves the formula. Its first zero as the threshold increases occurs at $t=k_*+1$, since $v_d>v_{d+1}$ ensures a drop. The loss theorem now gives both conclusions.
\end{proof}

\section{A refinement by starts}
Let $Z_j$ count the starts at level $j$ on a uniformly sampled board of the class. If exactly $s$ of the $b$ places after $j+1$ are nonempty, precisely $s$ newly inserted letters fail to start. Choose these places and put one letter in each. The remaining $a-s$ letters may be distributed among these $s$ places and the initial place. Thus
\[
 \sum_{\text{boards}}\prod_{j=1}^d z_j^{Z_j}
 =\prod_{j=1}^d
 \left(\sum_{s=0}^{\min(v_j,v_{j+1})}
 \binom{v_{j+1}}s\binom{v_j}s z_j^{v_j-s}\right).
\]
Since each factor at one counts the unrestricted insertions at that stage, normalization proves independence of the $Z_j$. The threshold formula is recovered by setting $z_j=0$ for $j<t$ and one elsewhere, using $0^0=1$.

For $a+b>0$, any particular place after a higher letter is nonempty with probability $a/(a+b)$ by reserving a copy there. Hence the expected number of starts at level $j$ is $a-ab/(a+b)=a^2/(a+b)$. Summing gives the expected number of distinct column heights. A missing level contributes zero even if the next one is also absent.

\lead{Eight columns.}
Take multiplicities $(2,3,3)$. There are $\binom52\binom63=200$ boards, each with $2^3 3^3=216$ full placements. Of these $H(2)=60$ boards avoid a compulsory square and $H(3)=3$ attain the minimum loss $1/3$. The list $(3,2,1,3,2,1,3,2)$ is an optimum. Its column heights are $(3,3,3,6,6,6,9,9)$. The increasing level order starts with one, so one square is compulsory even though the full placement count is unchanged.

\section{Enumeration and checks}
In the tables $a,b,c$ give positive multiplicities of levels one through three. When $a>b$, every board has a compulsory square by the threshold formula. We tabulate the remaining classes. The three loss columns are $H(1)-H(2)$, $H(2)-H(3)$ and $H(3)$. The orientation and column order are fixed. A board and its transpose are not identified by any additional symmetry.

The accompanying Python program enumerates legal level words on one through four for lengths up to six. It generates every full placement by choosing unused rows directly and accumulates square frequencies. The largest frequency is compared with the start rule. The program groups the resulting boards by level multiplicities and checks every threshold through five. Lean 4.19.0 checked natural number identities for the allowed step, forced drop and surviving choices twice. The probability argument and insertion bijection remain outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{8 columns}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&6&1458&14&7&1&6\\
1&2&5&972&63&21&22&20\\
1&3&4&648&140&35&93&12\\
1&4&3&432&175&35&140&0\\
1&5&2&288&126&21&105&0\\
1&6&1&192&49&7&42&0\\
2&2&4&324&90&75&9&6\\
2&3&3&216&200&140&57&3\\
2&4&2&144&225&135&90&0\\
2&5&1&96&126&66&60&0\\
3&3&2&72&200&190&10&0\\
3&4&1&48&175&155&20&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 12 classes, 5 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{9 columns}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&7&4374&16&8&1&7\\
1&2&6&2916&84&28&26&30\\
1&3&5&1944&224&56&138&30\\
1&4&4&1296&350&70&276&4\\
1&5&3&864&336&56&280&0\\
1&6&2&576&196&28&168&0\\
1&7&1&384&64&8&56&0\\
2&2&5&972&126&105&11&10\\
2&3&4&648&350&245&93&12\\
2&4&3&432&525&315&210&0\\
2&5&2&288&441&231&210&0\\
2&6&1&192&196&91&105&0\\
3&3&3&216&400&380&19&1\\
3&4&2&144&525&465&60&0\\
3&5&1&96&336&276&60&0\\
4&4&1&48&350&345&5&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 16 classes, 7 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{10 columns}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&8&13122&18&9&1&8\\
1&2&7&8748&108&36&30&42\\
1&3&6&5832&336&84&192&60\\
1&4&5&3888&630&126&484&20\\
1&5&4&2592&756&126&630&0\\
1&6&3&1728&588&84&504&0\\
1&7&2&1152&288&36&252&0\\
1&8&1&768&81&9&72&0\\
2&2&6&2916&168&140&13&15\\
2&3&5&1944&560&392&138&30\\
2&4&4&1296&1050&630&414&6\\
2&5&3&864&1176&616&560&0\\
2&6&2&576&784&364&420&0\\
2&7&1&384&288&120&168&0\\
3&3&4&648&700&665&31&4\\
3&4&3&432&1225&1085&140&0\\
3&5&2&288&1176&966&210&0\\
3&6&1&192&588&448&140&0\\
4&4&2&144&1050&1035&15&0\\
4&5&1&96&756&726&30&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 20 classes, 8 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{11 columns}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&9&39366&20&10&1&9\\
1&2&8&26244&135&45&34&56\\
1&3&7&17496&480&120&255&105\\
1&4&6&11664&1050&210&780&60\\
1&5&5&7776&1512&252&1255&5\\
1&6&4&5184&1470&210&1260&0\\
1&7&3&3456&960&120&840&0\\
1&8&2&2304&405&45&360&0\\
1&9&1&1536&100&10&90&0\\
2&2&7&8748&216&180&15&21\\
2&3&6&5832&840&588&192&60\\
2&4&5&3888&1890&1134&726&30\\
2&5&4&2592&2646&1386&1260&0\\
2&6&3&1728&2352&1092&1260&0\\
2&7&2&1152&1296&540&756&0\\
2&8&1&768&405&153&252&0\\
3&3&5&1944&1120&1064&46&10\\
3&4&4&1296&2450&2170&276&4\\
3&5&3&864&3136&2576&560&0\\
3&6&2&576&2352&1792&560&0\\
3&7&1&384&960&680&280&0\\
4&4&3&432&2450&2415&35&0\\
4&5&2&288&2646&2541&105&0\\
4&6&1&192&1470&1365&105&0\\
5&5&1&96&1512&1506&6&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 25 classes, 10 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{12 columns (part 1)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&10&118098&22&11&1&10\\
1&2&9&78732&165&55&38&72\\
1&3&8&52488&660&165&327&168\\
1&4&7&34992&1650&330&1180&140\\
1&5&6&23328&2772&462&2280&30\\
1&6&5&15552&3234&462&2772&0\\
1&7&4&10368&2640&330&2310&0\\
1&8&3&6912&1485&165&1320&0\\
1&9&2&4608&550&55&495&0\\
1&10&1&3072&121&11&110&0\\
2&2&8&26244&270&225&17&28\\
2&3&7&17496&1200&840&255&105\\
2&4&6&11664&3150&1890&1170&90\\
2&5&5&7776&5292&2772&2510&10\\
2&6&4&5184&5880&2730&3150&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 15 classes, 9 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{12 columns (part 2)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
2&7&3&3456&4320&1800&2520&0\\
2&8&2&2304&2025&765&1260&0\\
2&9&1&1536&550&190&360&0\\
3&3&6&5832&1680&1596&64&20\\
3&4&5&3888&4410&3906&484&20\\
3&5&4&2592&7056&5796&1260&0\\
3&6&3&1728&7056&5376&1680&0\\
3&7&2&1152&4320&3060&1260&0\\
3&8&1&768&1485&981&504&0\\
4&4&4&1296&4900&4830&69&1\\
4&5&3&864&7056&6776&280&0\\
4&6&2&576&5880&5460&420&0\\
4&7&1&384&2640&2360&280&0\\
5&5&2&288&5292&5271&21&0\\
5&6&1&192&3234&3192&42&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 15 classes, 3 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{13 columns (part 1)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&11&354294&24&12&1&11\\
1&2&10&236196&198&66&42&90\\
1&3&9&157464&880&220&408&252\\
1&4&8&104976&2475&495&1700&280\\
1&5&7&69984&4752&792&3855&105\\
1&6&6&46656&6468&924&5538&6\\
1&7&5&31104&6336&792&5544&0\\
1&8&4&20736&4455&495&3960&0\\
1&9&3&13824&2200&220&1980&0\\
1&10&2&9216&726&66&660&0\\
1&11&1&6144&144&12&132&0\\
2&2&9&78732&330&275&19&36\\
2&3&8&52488&1650&1155&327&168\\
2&4&7&34992&4950&2970&1770&210\\
2&5&6&23328&9702&5082&4560&60\\
2&6&5&15552&12936&6006&6930&0\\
2&7&4&10368&11880&4950&6930&0\\
2&8&3&6912&7425&2805&4620&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 18 classes, 10 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{13 columns (part 2)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
2&9&2&4608&3025&1045&1980&0\\
2&10&1&3072&726&231&495&0\\
3&3&7&17496&2400&2280&85&35\\
3&4&6&11664&7350&6510&780&60\\
3&5&5&7776&14112&11592&2510&10\\
3&6&4&5184&17640&13440&4200&0\\
3&7&3&3456&14400&10200&4200&0\\
3&8&2&2304&7425&4905&2520&0\\
3&9&1&1536&2200&1360&840&0\\
4&4&5&3888&8820&8694&121&5\\
4&5&4&2592&15876&15246&630&0\\
4&6&3&1728&17640&16380&1260&0\\
4&7&2&1152&11880&10620&1260&0\\
4&8&1&768&4455&3825&630&0\\
5&5&3&864&14112&14056&56&0\\
5&6&2&576&12936&12768&168&0\\
5&7&1&384&6336&6168&168&0\\
6&6&1&192&6468&6461&7&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 18 classes, 4 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{14 columns (part 1)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&12&1062882&26&13&1&12\\
1&2&11&708588&234&78&46&110\\
1&3&10&472392&1144&286&498&360\\
1&4&9&314928&3575&715&2356&504\\
1&5&8&209952&7722&1287&6155&280\\
1&6&7&139968&12012&1716&10254&42\\
1&7&6&93312&13728&1716&12012&0\\
1&8&5&62208&11583&1287&10296&0\\
1&9&4&41472&7150&715&6435&0\\
1&10&3&27648&3146&286&2860&0\\
1&11&2&18432&936&78&858&0\\
1&12&1&12288&169&13&156&0\\
2&2&10&236196&396&330&21&45\\
2&3&9&157464&2200&1540&408&252\\
2&4&8&104976&7425&4455&2550&420\\
2&5&7&69984&16632&8712&7710&210\\
2&6&6&46656&25872&12012&13845&15\\
2&7&5&31104&28512&11880&16632&0\\
2&8&4&20736&22275&8415&13860&0\\
2&9&3&13824&12100&4180&7920&0\\
2&10&2&9216&4356&1386&2970&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 21 classes, 11 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{14 columns (part 2)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
2&11&1&6144&936&276&660&0\\
3&3&8&52488&3300&3135&109&56\\
3&4&7&34992&11550&10230&1180&140\\
3&5&6&23328&25872&21252&4560&60\\
3&6&5&15552&38808&29568&9240&0\\
3&7&4&10368&39600&28050&11550&0\\
3&8&3&6912&27225&17985&9240&0\\
3&9&2&4608&12100&7480&4620&0\\
3&10&1&3072&3146&1826&1320&0\\
4&4&6&11664&14700&14490&195&15\\
4&5&5&7776&31752&30492&1255&5\\
4&6&4&5184&44100&40950&3150&0\\
4&7&3&3456&39600&35400&4200&0\\
4&8&2&2304&22275&19125&3150&0\\
4&9&1&1536&7150&5890&1260&0\\
5&5&4&2592&31752&31626&126&0\\
5&6&3&1728&38808&38304&504&0\\
5&7&2&1152&28512&27756&756&0\\
5&8&1&768&11583&11079&504&0\\
6&6&2&576&25872&25844&28&0\\
6&7&1&384&13728&13672&56&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 21 classes, 5 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{15 columns (part 1)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
1&1&13&3188646&28&14&1&13\\
1&2&12&2125764&273&91&50&132\\
1&3&11&1417176&1456&364&597&495\\
1&4&10&944784&5005&1001&3164&840\\
1&5&9&629856&12012&2002&9380&630\\
1&6&8&419904&21021&3003&17850&168\\
1&7&7&279936&27456&3432&24017&7\\
1&8&6&186624&27027&3003&24024&0\\
1&9&5&124416&20020&2002&18018&0\\
1&10&4&82944&11011&1001&10010&0\\
1&11&3&55296&4368&364&4004&0\\
1&12&2&36864&1183&91&1092&0\\
1&13&1&24576&196&14&182&0\\
2&2&11&708588&468&390&23&55\\
2&3&10&472392&2860&2002&498&360\\
2&4&9&314928&10725&6435&3534&756\\
2&5&8&209952&27027&14157&12310&560\\
2&6&7&139968&48048&22308&25635&105\\
2&7&6&93312&61776&25740&36036&0\\
2&8&5&62208&57915&21879&36036&0\\
2&9&4&41472&39325&13585&25740&0\\
2&10&3&27648&18876&6006&12870&0\\
2&11&2&18432&6084&1794&4290&0\\
2&12&1&12288&1183&325&858&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 24 classes, 12 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.
\clearpage\subsection*{15 columns (part 2)}
Each class has $a,b,c$ copies of the levels one, two and three. The last three columns count boards according to the largest fraction of placements lost.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrrr}\toprule
$a$&$b$&$c$&placements&boards&all&half&third\\\midrule
3&3&9&157464&4400&4180&136&84\\
3&4&8&104976&17325&15345&1700&280\\
3&5&7&69984&44352&36432&7710&210\\
3&6&6&46656&77616&59136&18460&20\\
3&7&5&31104&95040&67320&27720&0\\
3&8&4&20736&81675&53955&27720&0\\
3&9&3&13824&48400&29920&18480&0\\
3&10&2&9216&18876&10956&7920&0\\
3&11&1&6144&4368&2388&1980&0\\
4&4&7&34992&23100&22770&295&35\\
4&5&6&23328&58212&55902&2280&30\\
4&6&5&15552&97020&90090&6930&0\\
4&7&4&10368&108900&97350&11550&0\\
4&8&3&6912&81675&70125&11550&0\\
4&9&2&4608&39325&32395&6930&0\\
4&10&1&3072&11011&8701&2310&0\\
5&5&5&7776&63504&63252&251&1\\
5&6&4&5184&97020&95760&1260&0\\
5&7&3&3456&95040&92520&2520&0\\
5&8&2&2304&57915&55395&2520&0\\
5&9&1&1536&20020&18760&1260&0\\
6&6&3&1728&77616&77532&84&0\\
6&7&2&1152&61776&61524&252&0\\
6&8&1&768&27027&26775&252&0\\
7&7&1&384&27456&27448&8&0\\
\bottomrule\end{tabular}\end{center}
\lead{Comparison.} Among these 25 classes, 7 permit a board with loss at most a third. The number of placements is per board. Only classes with $1\le a\le b$ and $c\ge1$ enter the tables.

\end{document}